\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\fl}[1]{\left\lfloor #1 \right\rfloor}
\newcommand{\WS}{W_{S}}

\title[Subadditivity of $\Psi(x,y)$ for every $y$]{Subadditivity of the smooth number counting function\\ for every smoothness bound}
\author{Trevor Cappallo}
\date{November 22, 2026}

\begin{document}

\begin{abstract}
Let $\Psi(x,y)$ be the number of positive integers up to $x$ with no prime factor exceeding $y$.
Hildebrand proved in 1985 that $\Psi(x+z,y)\le\Psi(x,y)+\Psi(z,y)$ for all $x,z\ge y$, provided that $y$ is sufficiently large, and Granville asked whether the inequality holds for all $x,z>y\ge 2$.
We give an elementary proof that it does.
The inequality also holds for all nonnegative integers $x$ and $z$.
The proof follows Hildebrand's method, with his estimates replaced by exact statements.
We are not aware of an earlier proof for all $y$, but our literature search was not exhaustive; see Section~\ref{ss:priority}.
\end{abstract}

\maketitle

\section{Introduction}

For real $x\ge 0$ and $y\ge 2$ let $\Psi(x,y)$ denote the number of integers $m$ with $1\le m\le x$ all of whose prime factors are at most $y$. Hildebrand \cite[Theorem~4]{Hil85} proved that there is a constant $y_1$, which he does not specify, such that
\begin{equation}\label{eq:sub}
\Psi(x+z,y)\ \le\ \Psi(x,y)+\Psi(z,y)
\end{equation}
for all $y\ge y_1$ and all $x,z\ge y$. In other words, once $y$ is large, an interval $(x,x+z]$ with $x,z\ge y$ never contains more $y$-smooth integers than the initial interval $[1,z]$ of the same length. In his survey of smooth numbers, Granville \cite[Section~1.4, p.~274]{Gra08} quotes this bound for sufficiently large $y$ and asks whether it holds for all $x,z>y\ge 2$. This note answers the question in the affirmative.

\begin{theorem}\label{thm:int}
Let $y\ge 2$ be real. For all integers $a,b\ge 0$,
\[
\Psi(a+b,y)\ \le\ \Psi(a,y)+\Psi(b,y).
\]
Equivalently, any $n$ consecutive positive integers contain at most $\Psi(n,y)$ integers free of prime factors exceeding $y$.
\end{theorem}

\begin{theorem}\label{thm:real}
Let $y\ge 2$ be real. For all real $x,z\ge y$,
\[
\Psi(x+z,y)\ \le\ \Psi(x,y)+\Psi(z,y).
\]
If $x$ and $z$ are integers, the inequality is strict.
\end{theorem}

For real arguments a lower bound on $x$ and $z$ cannot be removed altogether: $\Psi(3,3)=3>2=2\,\Psi(3/2,3)$. Without any lower bound, Theorem~\ref{thm:int} still gives $\Psi(x+z,y)\le\Psi(x,y)+\Psi(z,y)+1$ for all real $x,z\ge 0$ and $y\ge 2$, because $\fl{x+z}\le\fl{x}+\fl{z}+1$.

The proof of Theorem~\ref{thm:int} uses nothing beyond the arithmetic--geometric mean inequality and the trivial bound $\pi(p)\le p/2$ for primes $p\ge 11$. Theorem~\ref{thm:real} uses in addition the theorem of Sylvester and Schur \cite{Syl92,Erd34}: if $N\ge 2k\ge 2$, then $\binom{N}{k}$ has a prime factor exceeding $k$.

\subsection{Relation to Hildebrand's proof}
The method is Hildebrand's. His starting point is the identity \cite[(3)]{Hil85}
\[
\Psi(x,y)\log x-\int_1^x\frac{\Psi(t,y)}{t}\,dt\ =\sum_{\substack{r^k\le x\\ r\le y}}\Psi\!\left(\frac{x}{r^k},y\right)\log r ,
\]
where $r$ runs over primes, which he applies at $x+z$ and at $x$ and then iterates. The left side is $\sum\log s$ over the $y$-smooth $s\le x$, and in that form the identity is Lemma~\ref{lem:hil} below. Applied to an interval, it produces terms caused by rounding $x/r^k$ and $z/r^k$ to integers. In the proof of \cite[Theorem~4]{Hil85} these terms are bounded by $\pi(y)\log(2x)$, the range $y\le z\le 4y$ is treated separately by means of \cite[Theorem~1 and Lemma~2]{Hil85}, and in both ranges the argument is closed by estimates that are valid only when $y$ is sufficiently large; this is where the restriction on $y$ enters. Hildebrand also remarks, after the statement of his Theorem~4, that the condition $x,z\ge y$ could be dropped for positive integers $x$ and $z$, which is the form of Theorem~\ref{thm:int}.

What is new here is bookkeeping. We keep the identity as an equality for integer arguments (equation~\eqref{eq:I}), account for the rounding terms exactly (Lemma~\ref{lem:K}), treat the range $x+z\le p^2$ by an exact formula, and close the argument with an elementary inequality that holds for every prime (Lemma~\ref{lem:L}).

\subsection{Status of the question}\label{ss:priority}
We are not aware of a previous proof of \eqref{eq:sub} for all $y\ge 2$, and we make no stronger claim than that. The evidence is as follows. Recent papers continue to quote \eqref{eq:sub} with Hildebrand's restriction: Granville and Lamzouri \cite[Lemma~3.2]{GL26} state it for $y\ge y_0$ with an unspecified constant $y_0$, Gorodetsky \cite[proof of Lemma~3.5]{Gor25} for $y\ge C$, and Wright \cite[(5)]{Wri25} for a sufficiently large smoothness bound. A November 2026 search of citations to \cite{Hil85} and \cite{Gra08}, including full-text searches where available, found no earlier proof or report that Granville's question had been settled. That search did not have full-text coverage of every citing paper, so a proof may exist that it missed. We would be grateful for a reference if so.

\section{Notation and Hildebrand's identity}

Throughout, $y\ge 2$ is fixed and $p$ is the largest prime not exceeding $y$. Let $S$ be the set of positive integers all of whose prime factors are at most $p$ (so $1\in S$), and write
\[
\Psi(t)=\Psi(t,y)=\#\{s\in S: s\le t\},\qquad T(t)=\sum_{\substack{s\in S\\ s\le t}}\log s\qquad(t\ge 0).
\]
The letter $r$ always denotes a prime, and $\pi(p)$ is the number of primes $r\le p$. For integers $a,b\ge 0$ put
\[
E(a,b)=\Psi(a)+\Psi(b)-\Psi(a+b).
\]
Theorem~\ref{thm:int} states that $E(a,b)\ge 0$.

\begin{lemma}[Hildebrand's identity]\label{lem:hil}
For every $t\ge 0$,
\[
T(t)=\sum_{r\le p}\ \sum_{k\ge 1}\Psi\!\left(\frac{t}{r^k}\right)\log r .
\]
\end{lemma}

\begin{proof}
For $s\in S$ we have $\log s=\sum\log r$, the sum being over the pairs $(r,k)$ with $k\ge 1$ and $r^k\mid s$. The elements $s\le t$ of $S$ divisible by $r^k$ are the numbers $r^ks'$ with $s'\in S$ and $s'\le t/r^k$. Summing over $s\le t$ gives the claim.
\end{proof}

\section{Proof of Theorem \ref{thm:int}}

We prove $E(a,b)\ge 0$ by strong induction on $a+b$. Write $x=\max(a,b)$ and $n=\min(a,b)$. If $n=0$ then $E(x,0)=\Psi(0)=0$. Let $n\ge 1$ and suppose that $E(a',b')\ge 0$ whenever $a'+b'<x+n$. Let $W$ be the set of integers in $(x,x+n]$ and $\WS=W\cap S$, so that
\[
E(x,n)=\Psi(n)-\#\WS .
\]

\medskip
\noindent\textbf{Case 1: $n\le p$.} Every positive integer up to $p$ lies in $S$, so $\Psi(n)=n=\#W\ge\#\WS$.

\medskip
\noindent\textbf{Case 2: $x+n\le p^2$.} A positive integer $m\le p^2$ outside $S$ has exactly one prime factor $r>p$, to the first power, since two such factors would give $m\ge(p+1)^2$. Hence $t-\Psi(t)=\sum_{r>p}\fl{t/r}$ for every integer $0\le t\le p^2$, and therefore
\begin{equation}\label{eq:case2}
E(x,n)=\sum_{r>p}\left(\fl{\frac{x+n}{r}}-\fl{\frac{x}{r}}-\fl{\frac{n}{r}}\right)\ \ge\ 0 .
\end{equation}

\medskip
\noindent\textbf{Case 3: $p<n\le x$ and $x+n>p^2$.} This case is settled by the following proposition, which gives slightly more than is needed.

\begin{proposition}\label{prop:main}
Let $p<n\le x$ be integers with $x+n>p^2$, and suppose that $E(a',b')\ge 0$ for all integers $a',b'\ge 0$ with $a'+b'<x+n$. Then $E(x,n)\ge 1$.
\end{proposition}

The rest of this section proves Proposition~\ref{prop:main}, assuming Lemma~\ref{lem:L}, which is proved in Section~\ref{sec:L}. Note that $x\ge n\ge 3$, so $\log x>0$.

\subsection{The identity}
For a prime power $q=r^k$ with $r\le p$ and $k\ge 1$, put
\[
\delta(q)=\fl{\frac{x+n}{q}}-\fl{\frac{x}{q}}-\fl{\frac{n}{q}}\in\{0,1\},
\qquad
\chi(q)=\begin{cases}1&\text{if }\delta(q)=1\text{ and }\fl{(x+n)/q}\in S,\\ 0&\text{otherwise.}\end{cases}
\]
Since $\Psi(c+1)-\Psi(c)$ is $1$ or $0$ according as $c+1\in S$ or not,
\[
\Psi\!\left(\fl{\frac{x+n}{q}}\right)-\Psi\!\left(\fl{\frac{x}{q}}\right)-\Psi\!\left(\fl{\frac{n}{q}}\right)=\chi(q)-E\!\left(\fl{\frac{x}{q}},\fl{\frac{n}{q}}\right).
\]
Apply Lemma~\ref{lem:hil} at $t=x+n$, $x$ and $n$ and subtract. With
\[
X=\sum_{q=r^k}\chi(q)\log r,\qquad \Sigma=\sum_{q=r^k}E\!\left(\fl{\frac{x}{q}},\fl{\frac{n}{q}}\right)\log r
\]
(both sums are finite, as the terms vanish for $q>x+n$), this gives $T(x+n)-T(x)-T(n)=X-\Sigma$. On the other hand
\[
T(x+n)-T(x)=\sum_{m\in\WS}\log m=\#\WS\cdot\log x+A,\qquad A=\sum_{m\in\WS}\log\frac{m}{x}\ \ge 0 .
\]
Substituting $\#\WS=\Psi(n)-E(x,n)$ we obtain the exact identity
\begin{equation}\label{eq:I}
E(x,n)\log x=\Psi(n)\log x-T(n)+A-X+\Sigma .
\end{equation}
Every pair occurring in $\Sigma$ has $\fl{x/q}+\fl{n/q}\le(x+n)/2<x+n$, so $\Sigma\ge 0$ by the induction hypothesis.

\begin{example}
Let $p=3$, $x=5$, $n=4$. Then $\WS=\{6,8,9\}$, $\Psi(4)=4$ and $E(5,4)=1$. Here $A=\log\frac{432}{125}$, $T(4)=\log 24$, the prime powers with $\chi(q)=1$ are $8$, $3$ and $9$, so $X=\log 18$, and $\Sigma=0$. Identity \eqref{eq:I} reads $\log 5=\log\bigl(\frac{625}{24}\cdot\frac{432}{125}\cdot\frac{1}{18}\bigr)$.
\end{example}

\subsection{The rounding terms}

\begin{lemma}\label{lem:K}
With the notation above, $A-X\ge-\pi(p)\log x$.
\end{lemma}

\begin{proof}
For each prime $r\le p$ let $\ell_r\ge 0$ be the integer with $r^{\ell_r}\le n<r^{\ell_r+1}$, and let $L=\sum_{r\le p}\ell_r\log r$. Split $X=X_{\le}+X_{>}$ according to whether $q\le n$ or $q>n$.

There are exactly $\ell_r$ powers of $r$ not exceeding $n$, and $\chi\le 1$, so $X_{\le}\le L$.

Let $q=r^k>n$. Then $\fl{n/q}=0$ and $\delta(q)$ is the number of multiples of $q$ in $W$, which is at most one because $W$ consists of $n<q$ consecutive integers. If $W$ contains a multiple $m$ of $q$, then $m/q=\fl{(x+n)/q}$, and $m/q\in S$ if and only if $m\in S$. Thus $\chi(q)=1$ exactly when some $m\in\WS$ is divisible by $q$, and so
\[
X_{>}=\sum_{m\in\WS}\ \sum_{\substack{r^k\mid m\\ r^k>n}}\log r=\sum_{m\in\WS}\log\frac{m}{\tau(m)},\qquad \tau(m)=\prod_{r\mid m}r^{\min(v_r(m),\,\ell_r)},
\]
where $v_r(m)$ is the exponent of $r$ in $m$; indeed the number of $k$ with $r^k\mid m$ and $r^k>n$ is $\max(v_r(m)-\ell_r,0)$. Consequently
\[
A-X_{>}=\sum_{m\in\WS}\log\frac{\tau(m)}{x}.
\]
If $\tau(m)=m$, the term is $\log(m/x)>0$. Otherwise there is a prime $r$ with $v_r(m)\ge\ell_r+1$; choose one and call it $\rho(m)$. Since $r^{\ell_r+1}>n$, at most one element of $W$ is divisible by $r^{\ell_r+1}$, so $\rho$ is injective on the set of $m\in\WS$ with $\tau(m)\ne m$. For such $m$ and $r=\rho(m)$ we have $\tau(m)\ge r^{\ell_r}$, so the term is at least $-\log(x/r^{\ell_r})$, and $\log(x/r^{\ell_r})\ge 0$ because $r^{\ell_r}\le n\le x$. Hence
\[
A-X_{>}\ \ge\ -\sum_{r\le p}\log\frac{x}{r^{\ell_r}}=-\pi(p)\log x+L,
\]
and $A-X=(A-X_{>})-X_{\le}\ge-\pi(p)\log x$.
\end{proof}

\subsection{The closing inequality}
From \eqref{eq:I}, Lemma~\ref{lem:K} and $\Sigma\ge 0$,
\begin{equation}\label{eq:star}
E(x,n)\log x\ \ge\ \bigl(\Psi(n)-\pi(p)\bigr)\log x-T(n).
\end{equation}

\begin{lemma}\label{lem:L}
Let $p$ be a prime and $n>p$ an integer, and let $x_0=\max(n,\,p^2-n+1)$. Then for every real $x\ge x_0$,
\[
\bigl(\Psi(n)-\pi(p)\bigr)\log x\ >\ T(n).
\]
\end{lemma}

Under the hypotheses of Proposition~\ref{prop:main} we have $x\ge n$ and $x\ge p^2+1-n$, that is, $x\ge x_0$. So \eqref{eq:star} and Lemma~\ref{lem:L} give $E(x,n)\log x>0$, hence $E(x,n)\ge 1$. This proves Proposition~\ref{prop:main}, and with it Theorem~\ref{thm:int}. The window form of the theorem is the case $a=x$, $b=n$ for the integers $x+1,\dots,x+n$. \qed

\section{Proof of Lemma \ref{lem:L}}\label{sec:L}

Let $C$ be the set of elements of $S$ that are at most $n$ and not prime; in particular $1\in C$. Since $p<n$, the primes in $S\cap[1,n]$ are exactly the primes $r\le p$, so $\#C=\Psi(n)-\pi(p)\ge 1$ and $T(n)=\sum_{r\le p}\log r+\sum_{s\in C}\log s$. The left side of the lemma is increasing in $x$, so it suffices to take $x=x_0$, and then the claim is equivalent to
\begin{equation}\label{eq:Lprod}
\prod_{s\in C}\frac{x_0}{s}\ >\ \prod_{r\le p}r .
\end{equation}
Every factor on the left is at least $1$, because $s\le n\le x_0$. So we may discard factors.

Let $D$ be the set of non-primes in $[1,p]$. Every positive integer up to $p$ lies in $S$ and is less than $n$, so $D\subseteq C$; moreover $\#D=p-\pi(p)$ and $\prod_{s\in D}s\cdot\prod_{r\le p}r=p!$. Keeping only the factors with $s\in D$, we see that \eqref{eq:Lprod} follows from
\begin{equation}\label{eq:fact}
x_0^{\,p-\pi(p)}\ >\ p! .
\end{equation}
Since $x_0$ is at least the average of $n$ and $p^2-n+1$,
\begin{equation}\label{eq:x0}
x_0\ \ge\ \frac{p^2+1}{2}\ >\ \left(\frac{p+1}{2}\right)^{2},
\end{equation}
the second inequality being $(p-1)^2>0$.

\medskip
\noindent\textbf{The case $p\ge 11$.} The primes up to $p$ are $2$ and some of the $(p-1)/2$ odd numbers in $[3,p]$, one of which is $9$. Hence $\pi(p)\le(p-1)/2$ and $p-\pi(p)>p/2$. By \eqref{eq:x0} and the arithmetic--geometric mean inequality $p!\le\bigl(\frac{1+2+\dots+p}{p}\bigr)^{p}$,
\[
x_0^{\,p-\pi(p)}\ \ge\ x_0^{\,p/2}\ >\ \left(\frac{p+1}{2}\right)^{p}\ \ge\ p! ,
\]
which is \eqref{eq:fact}.

\medskip
\noindent\textbf{The cases $p=2,5,7$.} As $x_0$ is an integer, \eqref{eq:x0} gives $x_0\ge 3$, $13$, $25$ respectively, and \eqref{eq:fact} holds because $3>2!$, $13^2=169>5!=120$ and $25^3=15625>7!=5040$.

\medskip
\noindent\textbf{The case $p=3$.} Here \eqref{eq:x0} gives $x_0\ge 5$, and \eqref{eq:fact} can fail (for $n=5$ it reads $5>6$). But $n\ge 4$, so $C$ contains both $1$ and $4$, and the left side of \eqref{eq:Lprod} is at least $x_0\cdot\frac{x_0}{4}\ge\frac{25}{4}>6=2\cdot 3$. \qed

\section{Real arguments: proof of Theorem \ref{thm:real}}

\begin{proposition}\label{prop:strict}
If $a\ge b\ge p$ are integers, then $E(a,b)\ge 1$.
\end{proposition}

\begin{proof}
We use the Sylvester--Schur theorem in two equivalent forms: for $N\ge 2k\ge 2$ the binomial coefficient $\binom{N}{k}$ has a prime factor exceeding $k$; and the product of $k$ consecutive integers, each greater than $k$, has a prime factor exceeding $k$.

If $b=p$, then $E(a,p)=p-\#\bigl(S\cap(a,a+p]\bigr)$. The integers $a+1,\dots,a+p$ all exceed $p$, so one of them has a prime factor exceeding $p$ and is not in $S$. Hence $E(a,p)\ge 1$.

If $b>p$ and $a+b\le p^2$, then $E(a,b)$ is given by \eqref{eq:case2}. Since $a+b\ge 2b$, there is a prime $r>b$ dividing $\binom{a+b}{b}$. By Legendre's formula the exponent of $r$ in $\binom{a+b}{b}$ is $\sum_{k\ge 1}\bigl(\fl{(a+b)/r^k}-\fl{a/r^k}-\fl{b/r^k}\bigr)$, and the terms with $k\ge 2$ vanish because $r^2>p^2\ge a+b$. So the term $k=1$ equals $1$, and as $r>p$ it is one of the terms of \eqref{eq:case2}. Hence $E(a,b)\ge 1$.

If $b>p$ and $a+b>p^2$, Proposition~\ref{prop:main} applies, its hypothesis being supplied by Theorem~\ref{thm:int}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:real}]
Let $x,z\ge y$ be real, and put $a=\fl{x}$, $b=\fl{z}$. Then $a,b\ge p$, since $p\le y$ is an integer. By symmetry and Proposition~\ref{prop:strict}, $\Psi(a+b)\le\Psi(a)+\Psi(b)-1$, which is the asserted strict inequality when $x$ and $z$ are integers. In general $\fl{x+z}\le a+b+1$, so
\[
\Psi(x+z)\ \le\ \Psi(a+b+1)\ \le\ \Psi(a+b)+1\ \le\ \Psi(a)+\Psi(b)=\Psi(x)+\Psi(z). \qedhere
\]
\end{proof}

\section{Remarks}

\begin{remark}
The proof of Theorem~\ref{thm:int} uses no information about the distribution of primes: neither the prime number theorem nor Chebyshev-type bounds nor Bertrand's postulate. The Sylvester--Schur theorem enters only through Proposition~\ref{prop:strict}, in the two boundary ranges $b=p$ and $a+b\le p^2$. We do not know whether it can be avoided there.
\end{remark}

\begin{remark}
No computation is used in the proofs. As an independent check, the conclusions of Theorem~\ref{thm:int} and Proposition~\ref{prop:strict} were confirmed by direct enumeration for all primes $p\le 61$ and all $0\le b\le a\le 4000$, identity \eqref{eq:I} and Lemma~\ref{lem:K} on a range of triples $(p,n,x)$, and Lemma~\ref{lem:L} in exact integer arithmetic for all primes $p<n\le 700$. No counterexample was found.
\end{remark}

\subsection*{Acknowledgments and disclosure}
Claude (Anthropic) developed the induction and the rounding-term estimate in Lemma~\ref{lem:K}, and helped draft the manuscript. Codex (OpenAI) reviewed the argument, supplied the elementary proof of Lemma~\ref{lem:L}, and searched for prior work. Claude checked the proof of Lemma~\ref{lem:L}. At the time of writing the proof has not been refereed. Corrections, and references to earlier work on Granville's question, are welcome.

\end{document}